\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\|#1\right\|_\infty}
\title{Topology-dependent sharp achronal averaged-null rigidity in stationary optical slabs}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ORCID: 0009-0004-1291-515X}
\date{January 2, 2027}
\hypersetup{pdftitle={Topology-dependent sharp achronal averaged-null rigidity in stationary optical slabs},pdfauthor={Lin Tao}}
\begin{document}
\maketitle
\begin{abstract}
We determine how the topology of two transverse directions changes the strength of averaged null convergence on a calibrated stationary optical slab. On the compact torus, only the corotating radial rays are complete achronal null lines; their budget controls the transverse scales at order $\sqrt\varepsilon$ but permits nonflat lapse and dragging at zero budget. On the full real cover, normalized near-grazing lines strengthen the relative optical-scale and dragging bounds to order $\varepsilon^2$ while the absolute common scale remains of order $\sqrt\varepsilon$. With exactly one periodic direction, the result depends on its orientation: compact dragging permits order $\varepsilon$ dragging through a true axial screen shear, whereas real dragging retains the stronger order $\varepsilon^2$. We prove matching legal lower families satisfying the full budget on all complete achronal rays, not just sampled congruences. The results are geometric and conditional; they do not assert an energy inequality for quantum matter.
\end{abstract}
\section{The geometric contract}
Let $y$ and $z$ each be either real or periodic (with fixed positive periods), and $t,x\in\mathbb R$. With calibrated time and coordinates, consider
\begin{equation}
g=N^2(-dt^2+dx^2)+r^2(dy-\omega dt)^2+Z^2dz^2.\label{metric}
\end{equation}
The coefficients depend only on $x$ and are smooth with fixed $C^2$ caps, positive upper and lower bounds on $N,r,Z$, and stationary timelike margin $r|\omega|/N\le 1-\kappa$ for fixed $0<\kappa<1$. They equal $(N,r,Z,\omega)=(1,1,1,0)$ outside a fixed free subinterval of $[0,L]$ with nonempty interior. This is the stationary optical cylindrical metric of \cite{p353}, after a fixed exterior rescaling of the angular coordinate. Its local form stays fixed when changing the transverse identification. For lower bounds assume fixed nondegenerate smooth-product slack about flat space. Time orientation is future $\partial_t$; Ricci has the convention positive on a positive-curvature Riemannian sphere.

Normalize a future affine null geodesic by conserved $E=-g(\partial_t,k)=1$. For every complete achronal such ray impose
\begin{equation}
 I(k)=\int_{\mathbb R}\operatorname{Ric}(k,k)\dd\lambda\ge-\varepsilon.\label{budget}
\end{equation}
Achronal means that no pair of points on the ray can be joined by a timelike curve in that particular spacetime. If an integral is not defined absolutely, the condition can be read as an independent two-ended lower limit. All rays used in the upper proofs have ordinary finite integrals; all lower examples have the indicated finite integrals. The normalization $E=1$ is fixed for the quantitative condition.

\begin{theorem}[Sharp topology laws]\label{thm}
For small $\varepsilon>0$, the following entries give the sharp orders of the separate suprema of the indicated calibrated field departures over the class satisfying \eqref{budget}.
\begin{center}
\small
\begin{tabular}{lccccc}
\toprule
Transverse topology & $\norm{\omega}$ & $\norm{N/r-1}$ & $\norm{N/Z-1}$ & $\norm{r-Z}$ & scales $N,r,Z$\\
\midrule
both periodic & $1$ & $1$ & $1$ & $\sqrt\varepsilon$ & $1,\sqrt\varepsilon,\sqrt\varepsilon$\\
$y$ periodic, $z$ real & $\varepsilon$ & $\sqrt\varepsilon$ & $\varepsilon^2$ & $\sqrt\varepsilon$ & $\sqrt\varepsilon$ each\\
$y$ real, $z$ periodic & $\varepsilon^2$ & $\varepsilon^2$ & $\sqrt\varepsilon$ & $\sqrt\varepsilon$ & $\sqrt\varepsilon$ each\\
both real & $\varepsilon^2$ & $\varepsilon^2$ & $\varepsilon^2$ & $\varepsilon^2$ & $\sqrt\varepsilon$ each\\
\bottomrule
\end{tabular}
\end{center}
Here entries $1$ mean a nonzero fixed floor and finite upper bound, not a numerical equality. The scale departures are from their calibrated values $1$. In the first topology, at zero budget exactly $r=Z=1$ is required, with no additional restriction on legal $N,\omega$. In all other topologies zero budget is equivalent to calibrated flatness. Constants depend only on the fixed priors and periods, not on the unknown fields or $\varepsilon$. Each sharp lower is attained within the actual all-line condition \eqref{budget}; a single example need not saturate every separate supremum.
\end{theorem}

The distinction between pointwise null convergence and achronal averaged conditions is essential; see \cite{galloway,grahamolum}. The optical equation used below is classical, including the integrated regular-congruence identity (see also \cite{zhangzhou}). Our new issue is the sharp quantitative effect of global topology in this fixed stationary class. We use no dynamical energy equation and do not infer a stress sign from the metric.

\section{Which momenta survive achronality?}
The conserved charges for future affine null rays are
\[
 P=r^2(\dot y-\omega\dot t),\quad Q=Z^2\dot z,\quad
 E=N^2\dot t+\omega P=1,
\]
and
\begin{equation}
 N^4\dot x^2=(1-\omega P)^2-N^2(P^2/r^2+Q^2/Z^2)=:D.\label{D}
\end{equation}
Nullness implies $|P|\le rN\dot t$, so $1/(2-\kappa)\le N^2\dot t\le1/\kappa$. All affine velocities and accelerations are bounded on a fixed ray by the coefficient bounds, and $\dot t$ is uniformly positive. At a finite affine endpoint positions and velocities have finite limits (locally lift periodic directions). The smooth ODE extends, proving completeness and unbounded time in both directions, also at turning or trapped rays. In coordinate time the cone is
\begin{equation}
 x_t^2+(r/N)^2(y_t-\omega)^2+(Z/N)^2z_t^2=1.\label{cone}
\end{equation}

\begin{lemma}[Periodic momentum obstruction]\label{momentum}
If $y$ is periodic, every complete achronal null ray has $P=0$; if $z$ is periodic it has $Q=0$.
\end{lemma}
\begin{proof}
For $P\ne0$, its square contribution in \eqref{cone} is $P^2/(r^2N^2\dot t^2)\ge\eta>0$ uniform along the ray. Retain its exact $x,z$ paths over a long interval, compress duration by a factor $\alpha\in(\sqrt{1-\eta},1)$, and set new $y_t=\omega(x)$. The retained optical speed is strictly less than one. The new path is timelike and may end at a different point of the $y$ circle. Correct by its shortest arc in uniformly bounded time with $r|y_t|/N\le\kappa/2$, holding $x,z$ fixed. The margin makes the correction timelike. On a long enough interval time saved pays the correction and any spare time can be spent at rest. Thus the actual endpoints admit a timelike connection, contradicting achronality.

For $Q\ne0$ and periodic $z$, retain the exact $x,y$ paths and compress time. The new shifted optical vector equals the original divided by $\alpha$ plus $(0,(1/\alpha-1)r\omega/N)$; its norm is at most $[m+(1-\alpha)(1-\kappa)]/\alpha<1$ for $m=\sqrt{1-\eta}<1$ and $\alpha$ close enough to one. Hold $z$ fixed until a final bounded periodic correction. This proves the assertion without assuming bounded retained noncompact displacement.
\end{proof}
For any allowed $P,Q$ with $D>0$ everywhere and $1-\omega P>0$, the globally single-valued phase
\[
 S=-t+Py+Qz+\int_0^x\sqrt{D(s)}\dd s
\]
has future null gradient $k$, with $k^x=\sqrt D/N^2$. Here periodic directions have zero phase momenta by construction. Null gradient is affine because $\nabla_k k=\frac12\nabla(g(k,k))=0$. Every such ray crosses the entire line and is complete; $S$ is constant on it and strictly decreases on future timelike paths. Thus these rays truly are achronal. In particular if both directions are periodic, Lemma~\ref{momentum} leaves only the radial corotating rays $k_\pm=N^{-2}(\partial_t\pm\partial_x+\omega\partial_y)$, which are complete achronal by the same phase argument. We only need the sufficient noncompact phase families for upper bounds; no unjustified classification of other cover lines is required.

\section{Optical energy and the grazing bound}
For an affine gradient congruence write $B$ for the optical endomorphism of the positive two-dimensional screen quotient, $\theta=\operatorname{tr}B$. Affine Raychaudhuri for zero twist is $\dot\theta=-\operatorname{tr}(B^2)-\operatorname{Ric}(k,k)$, with $\operatorname{tr}(B^2)\ge\theta^2/2$. For each through ray in the flat collars the screen is constant and $\theta=0$. The full complete integral is the negative optical bulk.
For a radial ray the commuting screen representatives $\partial_y,\partial_z$ have Gram $\operatorname{diag}(r^2,Z^2)$, and $B$ eigenvalues $k(\log r),k(\log Z)$. Consequently
\begin{equation}
 I_{\rm rad}=-\int_0^L N^{-2}[(\log r)'^2+(\log Z)'^2]\dd x.\label{radial}
\end{equation}
Anchor at the flat collar and apply Cauchy--Schwarz to obtain $\norm{r-1}+\norm{Z-1}\le C\sqrt\varepsilon$. On the torus this is the entire condition by Lemma~\ref{momentum}.

For a noncompact unit transverse vector $v=(v_y,v_z)$ use momenta $(P,Q)=u v$. Set
\[
 A=\omega v_y+N\sqrt{v_y^2/r^2+v_z^2/Z^2},\quad
 B_-=\omega v_y-N\sqrt{v_y^2/r^2+v_z^2/Z^2}.
\]
The margin gives $A>0,B_-<0$ uniformly, and both are bounded. Outside the free strip $A=1,B_-=-1$. Then $D=(1-uA)(1-uB_-)>0$ for each $u<1/\max A$. This is a genuinely complete achronal subcritical phase as above. Denote $W=rZ\sqrt D$. The exact divergence gives $\theta=W'/(N^2 rZ)$; using $\dd\lambda=N^2\dd x/\sqrt D$,
\begin{equation}
 2\varepsilon\ge\int\theta^2\dd\lambda
 =4\int_0^L\frac{|(\sqrt W)'|^2}{N^2rZ}\dd x.\label{fourth}
\end{equation}
This is the fourth-root regularization of the actual weighted optical energy; there is no residual small $D$ denominator. Uniform Cauchy--Schwarz bounds the difference of $\sqrt W$ at any two points by $C\sqrt\varepsilon$. Choose a point maximizing $A$ and let $u\uparrow1/\max A$. At that point $\sqrt W\to0$. All other points obey the limiting bound, giving
\[
 D_*\le C\varepsilon^2,\quad
 D_*=(1-A/\max A)(1-B_-/\max A)\ge1-A/\max A.
\]
No integration of a potentially singular limiting ray is used. Since $A=1$ in the collar, $\norm{A-1}\le C\varepsilon^2$.

If $z$ is real, take $v=(0,1)$ to infer $\norm{N/Z-1}\le C\varepsilon^2$. If $y$ is real, take both $v=(1,0),(-1,0)$; they give $\norm{\omega}+\norm{N/r-1}\le C\varepsilon^2$. With at least one real transverse direction and \eqref{radial}, $N$ is within $C\sqrt\varepsilon$ of 1. These estimates prove every upper entry in Theorem~\ref{thm} except dragging for periodic $y$ and real $z$.

For that case, use $P=0,Q=q>0$ in a subcritical real axial family, $D=1-q^2(N/Z)^2$. Commuting screen vectors $\partial_y,q\partial_t+\partial_z$ have Gram
\[
 h=\begin{pmatrix}r^2&-r^2 q\omega\\-r^2q\omega&Z^2 D+r^2q^2\omega^2\end{pmatrix}
 =T^T\operatorname{diag}(r^2,J)T,\quad
 J=Z^2D,\quad T=\begin{pmatrix}1&-q\omega\\0&1\end{pmatrix}.
\]
Their optical bilinear form is $k^xh'/2$ by the commuting-vector Lie derivative and symmetry of the gradient congruence. Conjugate $h'$ by $T^{-1}$ and normalize by the diagonal square roots; the resulting symmetric matrix has entries $2r'/r,J'/J$ on the diagonal and $-rq\omega'/\sqrt J$ off diagonal. The full trace square is thus
\begin{equation}
 \operatorname{tr}B^2=(k^x)^2\left[(r'/r)^2+(J'/2J)^2+
                    \frac{r^2q^2(\omega')^2}{2J}\right].\label{shear}
\end{equation}
In particular $\int_0^L r^2q^2(\omega')^2/(2N^2 Z^2\sqrt D)\dd x\le\varepsilon$. At the axial grazing threshold $q_*=1/\max(N/Z)$, the preceding estimate gives $\sup D_*\le C\varepsilon^2$. For subcritical $q$ arbitrarily close to $q_*$, $q$ bounded below and $\sup D\le C\varepsilon^2+o(1)$, hence $\int(\omega')^2\dd x\le C\varepsilon\sqrt{C\varepsilon^2+o(1)}$. Take limit and anchor $\omega=0$: $\norm{\omega}\le C\varepsilon$. This shear term completes the upper bounds and zero-budget statements.

\section{Matching lower metrics under the full prior}
All examples below have fixed compact support and fit the caps for sufficiently small parameters. Choose a fixed nonnegative $C^\infty$ bump $b\le1$, positive on a free interval and infinitely flat at its endpoints, for example a normalized $\exp(-1/(x-x_l)-1/(x_r-x))$ there and zero elsewhere. Then $\int b'^2/b^{3/2}$ and $\int b'^2/\sqrt b$ are finite, and $|b'|/\sqrt b\to0$ at endpoints. Also $\int |b''|/\sqrt b<\infty$. All integrals with such denominators are over positive support. These facts follow from exponential vanishing.

\paragraph{Absolute conformal scale.}
Let $g=a^2g_0$, $a=1+s b$, with $g_0$ the flat calibrated metric, so $N=r=Z=a$, $\omega=0$. On the full real cover all normalized null geodesics are $k=a^{-2}\ell$ for constant flat null $\ell=(1,d_x,d_y,d_z)$ with $d_x^2+d_y^2+d_z^2=1$. Indeed the conformal Christoffel difference sends $\nabla^g_\ell\ell$ to $2\ell(\log a)\ell$, so these are null affine after rescaling, and exhaust by ODE uniqueness. With $n=\log a$, conformal Ricci contraction is $2 a^{-4}d_x^2[-n''+(n')^2]$ (substitution of $\Gamma^i_{jk}=\delta^i_j n_k+\delta^i_k n_j-(g_0)_{jk}(g_0)^{i l}n_l$ gives this directly). If $d_x=0$ it is zero; otherwise $\dd\lambda=a^2 |\dd x|/|d_x|$, so integration by parts yields
\begin{equation}
 I=-2|d_x|\int a^{-2}(n')^2\dd x
   =-2|d_x|s^2\int b'^2/(1+sb)^4\dd x.\label{conform}
\end{equation}
This is uniform even near $d_x=0$. A quotient achronal line lifts to a complete achronal line on the cover, since a timelike shortcut upstairs would project to one downstairs. Therefore the full-cover budget bound $-Cs^2$ gives true lower examples on every topology, with $s=c\sqrt\varepsilon$. This proves sharp absolute scale when at least one direction is real, and the transverse scale lower on the torus. On the torus $N$ and $\omega$ may instead be arbitrary legal compact perturbations with $r=Z=1$ by \eqref{radial}; fixed nonzero choices give the asserted floors, including relative ratios.

\paragraph{One weak compact relative scale.}
For compact $y$ and real $z$, choose $N=Z=1,\omega=0,r=e^{s b}$. Lemma~\ref{momentum} leaves $P=0$, $D=1-Q^2\ge0$. For $|Q|<1$ the true screen eigenvalues are $\pm\sqrt D\,s b'$ and zero (one sign determined by radial direction), so $I=-\sqrt D\,s^2\int b'^2$. If $|Q|=1$, $x$ constant and null Ricci zero, since flat base Ricci in the warped product has term $-r^{-1}\operatorname{Hess}r$ and $k^x=0$. This gives the $\sqrt\varepsilon$ lower for $N/r-1$ and $r-Z$. The same proof with $y,z$ interchanged, $N=r=1,\omega=0,Z=e^{sb}$, gives the weak compact axial ratio lower when $z$ periodic. These examples also give the anisotropy lower on a compact torus.

\paragraph{Compact dragging: a sharp larger shear.}
For periodic $y$, real $z$, set
\[
 N=1-a b,\quad r=Z=1,\quad \omega=d b,\qquad a,d>0.
\]
They can be independently small, including $d\gg a$. Achronal lines have $P=0$. If $|Q|>1$, $D=1-N^2Q^2\ge0$ implies $ab\ge1-1/|Q|>0$: the ray remains in a bounded slab and $|z_t|=|Q|N^2\le N\le1/|Q|<1$. Between distant endpoints a strict timelike path may travel by radial corotation to one fixed flat exterior point in bounded time, traverse the required real $z$ displacement at speed below one in time $|\Delta z|+1$, correct the circular $y$ coordinate over bounded time and return radially. Thus a uniform extra time beyond $|\Delta z|$ suffices, and the strict transverse slowdown excludes achronality on a long enough segment. No assumption of monotone or untrapped motion is used for these rays.

For $|Q|<1$, $D=1-(1-ab)^2Q^2>0$ and $x$ monotone. At $|Q|=1$, either the ray is constant $x$ in the flat complement by ODE uniqueness, or it is monotone in positive support with endpoints reached only at infinite affine time. The actual two terms of \eqref{shear} after changing from affine parameter to $|\dd x|$ are
\[
 \frac{D'^2}{4N^2D^{3/2}},\qquad
 \frac{Q^2\omega'^2}{2N^2\sqrt D}.
\]
For $|Q|\le1/2$ the denominator is bounded below. For $1/2\le|Q|\le1$, $D\ge c a b$, $|D'|\le Ca|b'|$. Thus the full bulk is bounded by $C(\sqrt a+d^2/\sqrt a)$, uniformly through grazing. At threshold $\theta=O(\sqrt a|b'|/\sqrt b)\to0$ at endpoints, so curvature integral equals negative bulk (absolute Ricci integrability follows from the specified flat bump). The actual constant flat rays contribute zero. Hence $a=c_a\varepsilon^2,d=c_d\varepsilon$ with fixed small constants puts all normalized achronal lines within budget and gives the strong axial ratio and dragging lower for this topology.

\paragraph{Full cover: simultaneous relative and dragging lower.}
On the real cover choose
\[
 N=1-a b,\quad r=1,\quad Z=1+c_1 a b,\quad
 \omega=c_0 a b
\]
with fixed $c_0,c_1\in(0,1/4)$ and small $a>0$. Let $p=\sqrt{P^2+Q^2}$. A ray with $p>1$ necessarily satisfies $1-\omega P\ge N\sqrt{P^2+Q^2/Z^2}$ and hence
\[
 ab\ge (p-1)/[p(1+c_0+c_1)]>0.
\]
It remains inside the slab and the transverse Euclidean speed satisfies $|(y_t,z_t)|\le|\omega|+N<1$ by a uniform positive margin for that ray. The same exterior shortcut as above with both coordinates real now costs at most $|\Delta(y,z)|+C$, so all supercritical rays are nonachronal. For $p\le1$, factorization in \eqref{D} gives $D\ge c(1-p+ab p)$, since $\sqrt{P^2+Q^2/Z^2}\le p$, $1-\omega P-Np\ge1-p+(1-c_0)ab p$. The other factor is bounded below. For $p<1$ rays are monotone; at $p=1$ the same endpoint alternatives as above apply. The two commuting screen representatives $P\partial_t+\partial_y,Q\partial_t+\partial_z$ have Gram
\[
 h=T^T\operatorname{diag}(1,Z^2)T-N^2 vv^T,\qquad
 v=(P,Q)^T,\quad T=I-\omega(1,0)^Tv^T.
\]
A rank-one determinant identity gives $\det h=Z^2D$. Its eigenvalues are positive for $D>0$, uniformly bounded above, so the inverse norm is at most $C/D$. Also $\norm{h'}\le Ca|b'|$. Therefore
\[
 \operatorname{tr} B^2
 =\tfrac14(k^x)^2\operatorname{tr}[(h^{-1/2}h'h^{-1/2})^2]
 \le Ca^2b'^2/D.
\]
For $p\le1/2$ this integrates to $O(a^2)$; for $p\ge1/2$ the affine measure gives $C a^2\int b'^2/D^{3/2}\le C\sqrt a\int b'^2/b^{3/2}$. Threshold expansion tends to zero by the flat bump condition and the trace-square estimate, as before. Constant flat rays have zero Ricci. Thus $a=c\varepsilon^2$ meets the full budget and gives all relative scales, anisotropy and dragging at order $\varepsilon^2$. Via covering lift this same full-cover lower gives the real dragging and strong angular ratio lower for real $y$, compact $z$. This finishes all entries of Theorem~\ref{thm}.

\section{Scope}
The global eikonal is a critical ingredient: a nonzero linear phase in a compact coordinate is not single-valued, and its cover geodesic may not project to an achronal geodesic. Conversely the lift of an achronal quotient line is achronal on the cover. These facts explain the topological dependence even with identical local coefficient classes. They do not identify quantum states or stress tensors on the different manifolds. If independently an Einstein equation with a calibrated total stress satisfies the corresponding achronal ANEC lower bound, its null contraction identifies $\varepsilon$ with $8\pi G$ times that energy deficit, cosmological constant dropping out. We do not prove any quantum energy inequality, construct a solution of an independently specified matter system, or claim generic metric rigidity beyond this calibrated stationary slab. At nonzero budget these are geometric departure bounds, not measurement noise rates.

\paragraph{AI assistance.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. Contact: \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X. All claims and their assumptions are stated explicitly for independent verification.

\end{document}